\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\R}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\step}[1]{\smallskip\noindent\emph{#1}\ }

\hypersetup{pdftitle={Sharp reverse Renyi entropy inequalities for sums of independent log-concave random variables}}
\title[Reverse R\'enyi entropy inequalities]{Sharp reverse R\'enyi entropy inequalities for sums of independent log-concave random variables}
\author{Jean Philipp Donie}
\address{Hasso Plattner Institute, University of Potsdam, Potsdam, Germany}
\email{JeanPhilipp.Donie@student.hpi.uni-potsdam.de}

\begin{document}

\begin{abstract}
Let $X_1,\dots,X_n$ be independent real random variables with log-concave densities, and let $p\ge2$ be real. We prove that the R\'enyi entropy of order $p$ of $X_1+\dots+X_n$ is at most that of $E_1+\dots+E_n$, where the $E_i$ are independent one-sided exponential variables with the same R\'enyi entropies of order $p$ as the $X_i$. No relation between the laws of the summands is assumed, and the bound is attained for every choice of the $n$ entropies. For $p>2$ and $n\ge2$ equality holds only if, up to translations and one common reflection, $X_i=E_i$ for all $i$; for $p=2$ the reflections may be chosen independently. The order $2$ is the exact threshold: for every $p\in(1,2)$ and every $n\ge2$ the inequality fails, whatever the entropies. The proof has three steps. Conditional transport reduces the problem to asymmetric Laplace densities. An energy identity at critical points shows that the $L^p$ norm of $h*g_r$, for an arbitrary log-concave $h$ and an asymmetric Laplace density $g_r$ with asymmetry parameter $r$, is quasi-concave in $r$, so that one-sided exponentials suffice. Finally, a comparison of truncated squares, $\int(A*\check C-s)_+^2>\int(A*C-s)_+^2$ for convolutions $A,C$ of one-sided exponential densities and all relevant $s>0$, shows that equal orientations are best for $p>2$ and worst for $1<p<2$. The inequality has been checked in the Lean proof assistant; a scalar inequality in the second step is proved there by exact computations inside the kernel.
\end{abstract}

\maketitle

\section{Introduction}

For a real random variable $X$ with density $f$ and $1<p<\infty$ the \emph{R\'enyi entropy} of order $p$ is $h_p(X)=-\frac1{p-1}\log\int f^p$, so that an upper bound for $h_p(X)$ is a lower bound for $\norm f_p$. For $w>0$ let
\[
 e_w(x)=\tfrac1w e^{-x/w}\1_{\{x\ge0\}},\qquad \check e_w(x)=e_w(-x),\qquad \norm{e_w}_p^p=\frac{w^{1-p}}p .
\]
We call $w$ the \emph{scale} of $e_w$. The entropy of a sum of independent variables with given entropies is bounded from below by entropy power inequalities. An upper bound needs a restriction on the densities, and log-concavity is the classical one. We determine the optimal upper bound on the line for every real order $p\ge2$ and any number of summands.

\begin{theorem}\label{thm:main}
Let $p\ge2$ be real, let $n\ge1$, let $f_1,\dots,f_n$ be log-concave probability densities on $\R$, and define $w_i>0$ by $\norm{e_{w_i}}_p=\norm{f_i}_p$, that is, $w_i=(p\int f_i^p)^{-1/(p-1)}$. Then
\begin{equation}\label{eq:main}
 \norm{f_1*\dots*f_n}_p\ \ge\ \norm{e_{w_1}*\dots*e_{w_n}}_p .
\end{equation}
Let $n\ge2$. If $p>2$, equality holds if and only if either every $f_i$ is a translate of $e_{w_i}$ or every $f_i$ is a translate of $\check e_{w_i}$. If $p=2$, equality holds if and only if every $f_i$ is a translate of $e_{w_i}$ or of $\check e_{w_i}$, independently for each $i$.
\end{theorem}

Equivalently, $h_p(X_1+\dots+X_n)\le h_p(E_1+\dots+E_n)$ for independent log-concave $X_i$ and independent exponential $E_i$ with $h_p(E_i)=h_p(X_i)$. The restriction on $p$ cannot be relaxed, for any $n\ge2$ and any scales.

\begin{theorem}\label{thm:threshold}
Let $n\ge2$ and $w_1,\dots,w_n>0$, and let $U$ be the convolution of $n$ densities, the $i$-th being $e_{w_i}$ or $\check e_{w_i}$, with both orientations occurring. Put $V=e_{w_1}*\dots*e_{w_n}$. Then $\norm U_p>\norm V_p$ for $p>2$, $\norm U_2=\norm V_2$, and $\norm U_p<\norm V_p$ for $1<p<2$.
\end{theorem}

Since $\norm{e_w}_p=\norm{\check e_w}_p$, the last statement says that \eqref{eq:main} fails for every $p\in(1,2)$. Theorem~\ref{thm:threshold} follows from a comparison that does not involve $p$.

\begin{theorem}[Truncated squares]\label{thm:blocks}
Let $A=e_{a_1}*\dots*e_{a_k}$ and $C=e_{c_1}*\dots*e_{c_m}$ with $k,m\ge1$, and put $\check C(x)=C(-x)$, $U=A*\check C$, $V=A*C$. Then $\max U>\max V$ and
\[
 \int_\R(U-s)_+^2\dd x\ >\ \int_\R(V-s)_+^2\dd x\qquad(0<s<\max U),
\]
with equality for $s=0$ and for $s\ge\max U$.
\end{theorem}

The remaining ingredient concerns the asymmetric Laplace densities
\begin{equation}\label{eq:g}
 g_{r,w}(x)=\tfrac1w\,g_r(x/w),\qquad g_r(u)=e^{-u/r}\1_{\{u\ge0\}}+e^{u/(1-r)}\1_{\{u<0\}}\qquad(0<r<1),
\end{equation}
completed by $g_{1,w}=e_w$ and $g_{0,w}=\check e_w$. This is the density of $w(rE-(1-r)E')$ with independent standard exponential $E,E'$. Its maximum is $1/w$, and $\norm{g_{r,w}}_p^p=w^{1-p}/p$ for \emph{every} $r\in[0,1]$. We call $r$ the \emph{split}.

\begin{theorem}[End points]\label{thm:end}
Let $h$ be a log-concave probability density on $\R$, let $w>0$ and let $p\ge2$ be real. Then $r\mapsto\norm{h*g_{r,w}}_p$ is quasi-concave on $[0,1]$, and for $0<r<1$
\[
 \norm{h*g_{r,w}}_p>\min\bigl\{\norm{h*e_w}_p,\ \norm{h*\check e_w}_p\bigr\}.
\]
\end{theorem}

\subsection*{Consequences}
Let $M_i=\norm{f_i}_\infty$. For a log-concave density $f$ the function $\alpha\mapsto\alpha\int f^\alpha$ is log-concave on $(0,\infty)$ and equals $1$ at $\alpha=1$ \cite[Theorem~2.9]{FMW}. The slope of its logarithm tends to $\log\norm f_\infty$ at infinity, so $p\int f^p\ge\norm f_\infty^{p-1}$, and hence $w_i\le1/M_i$ in Theorem~\ref{thm:main}. If $w<w'$, then $e_{w'}=\frac w{w'}e_w+(1-\frac w{w'})\,e_w*e_{w'}$, so that enlarging a scale does not increase the norm on the right of \eqref{eq:main}.

\begin{corollary}\label{cor:sup}
Let $p\ge2$ and let $f_1,\dots,f_n$ be log-concave probability densities with $M_i=\norm{f_i}_\infty$. Then $\norm{f_1*\dots*f_n}_p\ge\norm{e_{1/M_1}*\dots*e_{1/M_n}}_p$.
\end{corollary}

Letting $p\to\infty$ with the $f_i$ fixed we recover the sharp min-entropy inequality $\norm{f_1*\dots*f_n}_\infty\ge\norm{e_{1/M_1}*\dots*e_{1/M_n}}_\infty$ of \cite{Donie}. If all $w_i$ are equal, the right side of \eqref{eq:main} is the norm of a Gamma density, and Theorem~\ref{thm:main} takes the following form.

\begin{corollary}\label{cor:iid}
Let $p\ge2$ and let $X_1,\dots,X_n$ be independent with log-concave densities and equal R\'enyi entropies of order $p$. Then
\[
 h_p(X_1+\dots+X_n)\ \le\ h_p(X_1)+\frac{p\log\Gamma(n)+p(n-1)\log p-\log\Gamma(p(n-1)+1)}{p-1},
\]
with equality if the $X_i$ are identically distributed exponential variables. For $n=p=2$ the last term is $\log2$.
\end{corollary}

\subsection*{Related work}
At order $p=\infty$ the case $n=2$ is due to Fu and Li \cite{FuLi}, and the general case, with unequal maxima, was proved in \cite{Donie}. Two further formal proofs of the case $p=\infty$, the repositories \cite{YK} and \cite{LooseEnds}, appeared independently in December 2026; the first also contains the cases of equality. The question of finite orders with unequal entropies was left open in \cite{Donie}.

For two identically distributed summands more is known. At integer orders $p\ge2$, Aquila \cite{Aquila} obtained the sharp upper bound for $h_p(aX+bY)-h_p(X)$ when $X,Y$ are independent copies of a log-concave variable and $a,b>0$, together with a total variation stability estimate. Below the order $2$, Ky and Dang \cite{KyDang} proved for the Shannon entropy that $h(X+Y)-h(X)\le\gamma$ for independent copies $X,Y$, with equality for exponential variables and a linear stability estimate. This does not contradict Theorem~\ref{thm:threshold}: for standard exponential variables $h(E-E')=1+\log2$ exceeds $h(E+E')=1+\gamma$, so already at $p=1$ the hypothesis of identical distribution cannot be replaced by that of equal entropies. For differences, Han, Zhan, Zhou and Zhu \cite{HZZZ} obtained the sharp inequality $h_p(aX-bX')\le h_p(X)+\log(a+b)$ for independent copies and all $1\le p\le\infty$, together with its extension to higher dimensions. Fu and Li \cite{FuLi2} treat weighted differences of variables with different laws, with a correction term that measures the mismatch of the laws, and Pandis \cite{Pandis} treats general linear images of independent copies. In all these results the exponential law is extremal. For a single log-concave variable with fixed variance, extremality of exponential laws for the Shannon entropy was proved in \cite{MNR}; comparisons between R\'enyi entropies of different orders go back to \cite{FMW}.

\subsection*{Outline}
Section~\ref{sec:reduction} replaces each $f_i$ by an asymmetric Laplace density of the same $L^p$ norm. This step uses $p\ge2$ through a representation of the $(p-1)$-st power of a concave function by powers of tents. Section~\ref{sec:blocks} proves Theorems~\ref{thm:blocks} and \ref{thm:threshold}. We minimise $J_s(F)-J_s(G)$, where $J_s(f)=\int(f-s)_+^2$ and $F,G$ are $U,V$ after Gaussian smoothing, over the level $s$ \emph{and} the smoothing time; the first and second order conditions at a hypothetical negative minimum contradict the same statement for one exponential factor less. Section~\ref{sec:energy} contains an exact identity for the second derivative of $\int(h*g_r)^p$ at a critical split. It reduces Theorem~\ref{thm:end} to the positivity of a quadratic in an auxiliary function $U$, for which the identity also supplies an upper bound. Section~\ref{sec:scalar} reduces this positivity to a scalar inequality for two probability laws on the half line, which we prove by computer. Section~\ref{sec:proof} completes the proofs of Theorems~\ref{thm:end} and \ref{thm:main}, including equality for $p>2$; the order $p=2$ is treated in Section~\ref{sec:two}. Section~\ref{sec:limits} collects examples which show why simpler arguments fail, and Section~\ref{sec:formal} describes the formal proof.

\subsection*{Conventions}
Densities are log-concave probability densities on $\R$ unless stated otherwise. They are bounded and have an exponential upper envelope $f(x)\le Ce^{-c|x|}$. Convolutions of log-concave functions are log-concave \cite{Prekopa}.

\section{Reduction to asymmetric Laplace densities}\label{sec:reduction}

\begin{proposition}\label{prop:reduction}
Let $p\ge2$, let $f$ be a log-concave density, and let $w>0$ satisfy $\norm f_p=\norm{g_{r,w}}_p$. There is a probability measure $\nu=\nu_f$ on $[0,1]$ such that for every log-concave density $h$
\begin{equation}\label{eq:red}
 \norm{h*f}_p^p\ \ge\ \int_{[0,1]}\norm{h*g_{r,w}}_p^p\,\nu(\mathrm dr).
\end{equation}
If $\nu_f$ is the point mass at $1$ (at $0$), then $f$ is a translate of $e_w$ (of $\check e_w$).
\end{proposition}

The proof uses the density-quantile function $I_f(u)=f(F_f^{-1}(u))$, $0<u<1$, where $F_f$ is the distribution function of $f$. It is concave because $f$ is log-concave, it determines $f$ up to translation, and $\int f^p=\int_0^1I_f^{\,q}\dd u$ with $q=p-1$. For $g_{r,w}$ it equals $w^{-1}t_{1-r}$, where $t_a$ is the \emph{tent} with $t_a(a)=1$ that is affine on $[0,a]$ and on $[a,1]$ and vanishes at $0$ and $1$ (with $t_0(u)=1-u$ and $t_1(u)=u$). Note that $\int_0^1t_a^{\,q}=1/p$ for all $a$.

\begin{lemma}\label{lem:tents}
Let $q\ge1$ and let $I\ge0$ be concave on $(0,1)$. There is a finite measure $\mu$ on $[0,1]$ with $I^q=\int t_a^{\,q}\,\mu(\mathrm da)$ on $(0,1)$.
\end{lemma}

\begin{proof}
Let $I'$ be the right derivative and put
\[
 P(u)=\Bigl(\frac{I}{u}\Bigr)^{q-1}\bigl(I+(1-u)I'\bigr),\qquad
 R(u)=\Bigl(\frac{I}{1-u}\Bigr)^{q-1}\bigl(I-uI'\bigr).
\]
By concavity $I(u)/u$ and the value $I+(1-u)I'$ at $1$ of the tangent at $u$ are non-negative and non-increasing, while $I/(1-u)$ and the value $I-uI'$ at $0$ of the tangent are non-negative and non-decreasing. As $q\ge1$, $P$ is non-increasing and $R$ is non-decreasing. Moreover
\[
 u^qP+(1-u)^qR=I^q,\qquad u^{q-1}P-(1-u)^{q-1}R=I^{q-1}I'.
\]
Differentiating the first identity and inserting the second gives $u^q\dd P+(1-u)^q\dd R=0$. Hence $\mu=-u^q\dd P=(1-u)^q\dd R$ is a non-negative measure on $(0,1)$. Since $P(1-)=I(1-)^q$ and $R(0+)=I(0+)^q$, adding the atoms $I(0+)^q$ at $0$ and $I(1-)^q$ at $1$ we obtain
\[
 \int t_a(u)^q\mu(\mathrm da)=u^q\bigl(P(u)-P(1-)\bigr)+(1-u)^q\bigl(R(u)-R(0+)\bigr)+u^qP(1-)+(1-u)^qR(0+)=I(u)^q.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:reduction}]
Apply Lemma~\ref{lem:tents} with $q=p-1$ to $I=I_f$. Since $\int_0^1t_a^{\,q}=1/p$ and $\int I_f^{\,q}=\norm f_p^p=w^{-q}/p$, the measure $\mu$ has mass $w^{-q}$. Let $\nu$ be the image of $w^q\mu$ under $a\mapsto1-a$. If $\nu$ is a point mass at $0$ or $1$, then $I_f=I_{g_{r,w}}$ for that $r$, which is the last assertion.

Let $X\sim f$ and $Z\sim h$ be independent, $Y=X+Z$ and $K=f*h$. For $0<\omega<1$ let $x_\omega(y)$ be the $\omega$-quantile of $X$ given $Y=y$; the conditional density is proportional to $f(x)h(y-x)$. If $y<y'$, then $h(y'-x)/h(y-x)$ is non-decreasing in $x$ because $h$ is log-concave, so $x_\omega(y)\le x_\omega(y')$. By the same argument for $Z$, log-concavity of $f$ shows that $y-x_\omega(y)$ is non-decreasing. Thus $x_\omega$ has a derivative $b=b_\omega(y)\in[0,1]$ almost everywhere, and if $\omega$ is uniform and independent of $Y$, then $(x_\omega(Y),Y)$ has the law of $(X,Y)$.

Let $T_r$ be the increasing map that transports $f$ to $g_{r,w}$. On the interior of the support of $f$ it is locally Lipschitz with $T_r'(x)=f(x)/g_{r,w}(T_r(x))=wI_f(u)/t_{1-r}(u)>0$, $u=F_f(x)$. By Lemma~\ref{lem:tents}, for almost every $x$,
\begin{equation}\label{eq:mean1}
 \int T_r'(x)^{-q}\,\nu(\mathrm dr)=I_f(u)^{-q}\int t_a(u)^q\mu(\mathrm da)=1 .
\end{equation}
Given $\omega$, $T_r(X)+Z$ has the law of $\Phi_\omega(Y)$ with $\Phi_\omega(y)=T_r(x_\omega(y))+y-x_\omega(y)$ and $\Phi_\omega'=b\,T_r'+1-b>0$. Its density $\rho_\omega$ satisfies $\int\rho_\omega^p=\int K^p(\Phi_\omega')^{-q}\dd y$. As $h*g_{r,w}=\int_0^1\rho_\omega\dd\omega$, Jensen's inequality and the convexity of $t\mapsto t^{-q}$ give
\[
 \norm{h*g_{r,w}}_p^p\le\int_0^1\!\!\int K^p\bigl(b\,T_r'+1-b\bigr)^{-q}\dd y\dd\omega
 \le\int_0^1\!\!\int K^p\bigl(b\,(T_r')^{-q}+1-b\bigr)\dd y\dd\omega ,
\]
where $T_r'$ is evaluated at $x_\omega(y)$. Integrating over $\nu$ and using \eqref{eq:mean1} we get $\int K^p=\norm{h*f}_p^p$ on the right.
\end{proof}

Applying Proposition~\ref{prop:reduction} to one factor after the other we obtain, with $\nu_i=\nu_{f_i}$ and
\begin{equation}\label{eq:Fdef}
 \mathcal N(r_1,\dots,r_n)=\norm{g_{r_1,w_1}*\dots*g_{r_n,w_n}}_p^p ,
\end{equation}
the inequality
\begin{equation}\label{eq:allred}
 \norm{f_1*\dots*f_n}_p^p\ \ge\ \int\mathcal N\dd(\nu_1\otimes\dots\otimes\nu_n)\ \ge\ \min_{[0,1]^n}\mathcal N .
\end{equation}

\begin{remark}
The assumption $p\ge2$ enters only through the sign of $\mu$. For $q<1$ the function $P$ need not be monotone, and for uniform $f$ the measure $\mu$ is negative on $(0,1)$.
\end{remark}

\section{Equal orientations: comparison of truncated squares}\label{sec:blocks}

In this section $A=e_{a_1}*\dots*e_{a_k}$ and $C=e_{c_1}*\dots*e_{c_m}$ with $k,m\ge1$. Let $\gamma_t$ be the centred Gaussian density of variance $2t$, with $\gamma_0=\delta_0$, and put
\[
 B=C*\gamma_t,\qquad F=A*\check B=(A*\check C)*\gamma_t,\qquad G=A*B=(A*C)*\gamma_t .
\]
For $s\ge0$ and an integrable bounded $f\ge0$ let $J_s(f)=\int(f-s)_+^2\dd x$. We show that for all $t\ge0$
\begin{equation}\label{eq:J}
 \max F>\max G\qquad\text{and}\qquad J_s(F)>J_s(G)\quad(0<s<\max F).
\end{equation}
For $t=0$ this is Theorem~\ref{thm:blocks}. We use repeatedly that $f=e_a*q$ satisfies
\begin{equation}\label{eq:res}
 f(x)=\frac{e^{-x/a}}a\int_{-\infty}^xe^{y/a}q(y)\dd y,\qquad q=f+af',
\end{equation}
the second identity almost everywhere and at all continuity points of $q$.

\subsection{Profiles}
For $t>0$ the densities occurring here are positive and analytic on $\R$. For $t=0$ they are analytic on each open half-line, and they are continuous unless they consist of a single exponential. They are log-concave and, being analytic and integrable, attain their maximum $h_f=\max f$ at one point $z_f$ (for $f=e_a$ we put $z_f=0$). For continuous $f$ and $0<s<h_f$ let $\ell_f(s)<r_f(s)$ be the two points at height $s$ and put
\[
 L_f(s)=f'(\ell_f(s))>0,\qquad R_f(s)=-f'(r_f(s))>0 .
\]
A corner inside the support occurs only at the mode of a two-sided density $e_a*\check e_c$, so $\ell_f$ and $r_f$ are $C^1$ with derivatives $1/L_f$ and $-1/R_f$.

\begin{lemma}\label{lem:score}
Let $f$ be a convolution of one or more densities $e_a$ with $\gamma_t$, $t\ge0$. Then $(\log f)'$ is convex on the interior of the support of $f$.
\end{lemma}

\begin{proof}
The assertion is clear for $\gamma_t$ with $t>0$ and for $e_a$. Let it hold for $q$, let $f=e_a*q$, and put $\chi=(\log q)'$, $\psi=(\log f)'$, $\rho=q/(af)$, $d=\chi-\psi$. By \eqref{eq:res} $\psi=\rho-1/a$, and $\rho'=\rho d$. Hence $\psi'=\rho d\le0$, so $d\le0$, and $Z=\psi''=\rho(d^2+d')$. Since $d''=\chi''-Z$, another differentiation gives
\begin{equation}\label{eq:Z}
 Z'=(3d-\rho)Z+\rho(\chi''-2d^3),\qquad \rho(\chi''-2d^3)\ge0 .
\end{equation}
If $t=0$, then $f(x)=x^{j-1}b(x)$ near $0+$ with $j\ge2$ factors and $b$ analytic, $b(0)>0$. So $Z>0$ near $0+$, and \eqref{eq:Z} keeps $Z$ non-negative. If $t>0$ and $Z(x)<0$ for some $x$, then \eqref{eq:Z} and $3d-\rho<0$ show that $Z(y)\le Z(x)<0$ for all $y<x$. Integration gives $\psi'(y)>0$ for $y$ far to the left, a contradiction.
\end{proof}

For a function $f$ and $d\in\R$ write $D_df(u)=f(d+u)-f(d-u)$.

\begin{lemma}\label{lem:centre}
Let $f\in\{A,B\}$. There is a continuous non-decreasing function $b_f$ on $[0,\infty)$ with $b_f(0)=z_f$ such that for $u>0$
\[
 b_f(u)<d\ \Rightarrow\ D_df(u)\le0,\qquad b_f(u)>d\ \Rightarrow\ D_df(u)\ge0 .
\]
In particular $D_df$ cannot pass from a positive to a negative value as $u>0$ increases. If $f$ is continuous, then $L_f\ge R_f$.
\end{lemma}

\begin{proof}
For $f=e_a$ take $b_f(u)=u$. Let $f$ be continuous, $\psi=(\log f)'$, $\ell=\ell_f(s)$, $r=r_f(s)$. Since $\log f$ takes the same value at $\ell$ and $r$, convexity of $\psi$ gives
\[
 0=\frac1{r-\ell}\int_\ell^r\psi\dd x\le\frac{\psi(\ell)+\psi(r)}2=\frac{L_f(s)-R_f(s)}{2s} .
\]
So the midpoint of $[\ell_f(s),r_f(s)]$ has derivative $\frac12(1/L_f-1/R_f)\le0$ in $s$. Let $b_f(u)$ be the midpoint of the superlevel interval of length $2u$; it is non-decreasing in $u$. By log-concavity $f(d+u)/f(d-u)$ is non-increasing in $d$ where both values are positive, and it equals $1$ for $d=b_f(u)$. If one value vanishes, the claim follows from the support of $f$.
\end{proof}

\begin{lemma}\label{lem:peaks}
$\max F>\max G$.
\end{lemma}

\begin{proof}
For $y,d\in\R$, writing the convolutions as integrals over $x=d+u$ and pairing $u$ with $-u$, we have
\begin{equation}\label{eq:mirror}
 F(y-2d)-G(y)=\int_0^\infty D_{y-d}A(u)\,D_dB(u)\dd u .
\end{equation}
This is the reflection identity of \cite[Section~3]{Donie}. Let $y=z_G$. If $y\ge z_A+z_B$, choose $v\ge0$ with $b_A(v)+b_B(v)=y$, which is possible since $b_A(v)\ge v$, and $d=b_B(v)$. By Lemma~\ref{lem:centre} both factors in \eqref{eq:mirror} are $\le0$ for $u<v$ and $\ge0$ for $u>v$. If $y<z_A+z_B$, take $d=z_B$; then both factors are $\ge0$ for all $u>0$. For large $u$ both are strictly positive: for $A$, and for $B$ if $t=0$, because the support is $[0,\infty)$; for $B$ and $t>0$ because $B(d-u)\le\gamma_t(d-u)$ for $u>d$ while $B(d+u)\ge ce^{-u/c_1}$ with some $c>0$. So the integral is positive.
\end{proof}

\subsection{The slopes on the left}

\begin{lemma}\label{lem:shift}
For no $b\in\R$ does $x\mapsto F(x)-G(x+b)$ take values of signs $-,+,-,+$ at four points $x_1<x_2<x_3<x_4$.
\end{lemma}

\begin{proof}
We have $F-G(\cdot+b)=A*q_0$ with $q_0(x)=B(-x)-B(x+b)=-D_{b/2}B(x+b/2)$. This is an odd function of $x+b/2$ whose signs on the positive half-line come in the order $+,-$ by Lemma~\ref{lem:centre}. On $\R$ the order is therefore $+,-,+,-$, where signs may be missing, and $q_0$ does not have the pattern $-,+,-,+$. Suppose $e_a*q$ has this pattern at $x_1<\dots<x_4$. By \eqref{eq:res} so does $T(x)=\int_{-\infty}^xe^{y/a}q(y)\dd y$. Then $T(x_1)$, $T(x_2)-T(x_1)$, $T(x_3)-T(x_2)$, $T(x_4)-T(x_3)$ have signs $-,+,-,+$, so that $q$ takes these signs on subsets of positive measure of four successive intervals. Removing the factors of $A$ one by one we reach a contradiction.
\end{proof}

\begin{proposition}\label{prop:left}
If $0<u<v<h_G$ and $L_F(u)>L_G(u)$, then $L_F(v)\ge L_G(v)$.
\end{proposition}

\begin{proof}
Put $\delta(s)=\ell_G(s)-\ell_F(s)$ on $(0,h_G)$, so that $\delta'=1/L_G-1/L_F$. We claim
\begin{equation}\label{eq:qc}
 \delta(s_2)\le\max\{\delta(s_1),\delta(s_3)\}\qquad(0<s_1<s_2<s_3<h_G).
\end{equation}
Otherwise choose $b$ strictly between the two sides and put $x_i=\min\{\ell_F(s_i),\ell_G(s_i)-b\}$; then $x_1<x_2<x_3$. At $x_i$ one of $F$ and $G(\cdot+b)$ has the value $s_i$ and the other one has not yet reached it, hence $\sgn(F(x_i)-G(x_i+b))=\sgn(\delta(s_i)-b)$. These signs are $-,+,-$. At $z_F>x_3$ the sign is $+$ by Lemma~\ref{lem:peaks}, which contradicts Lemma~\ref{lem:shift}. If now $\delta'(u)>0>\delta'(v)$, then $\delta$ has a maximum on $[u,v]$ exceeding both end values, contrary to \eqref{eq:qc}.
\end{proof}

\subsection{The slopes on the right}
Let $a=a_k$ and let $A_0$ be the convolution of the other factors of $A$ (with $A_0=\delta_0$ if $k=1$). Put
\begin{equation}\label{eq:PQ}
 P=A_0*\check B,\quad Q=A_0*B,\qquad F=e_a*P,\quad G=e_a*Q,\qquad P=F+aF',\quad Q=G+aG'.
\end{equation}

\begin{proposition}\label{prop:right}
$R_F(s)>R_G(s)$ for $0<s<h_G$.
\end{proposition}

\begin{proof}
We use induction on $k$ with $m$ and $t$ fixed. If $t=0$ and $k=m=1$, then $F(x)=(a+c_1)^{-1}e^{-x/a}$ for $x\ge0$, so $R_F(s)=s/a$, while $s-aR_G(s)=Q(r_G(s))>0$.

In all other cases $P$ and $Q$ are continuous. We have $h_P\ge h_Q$, by reflection if $k=1$ and by Lemma~\ref{lem:peaks} if $k>1$, and
\begin{equation}\label{eq:prec}
 R_P(v)\ge R_Q(v)\qquad(0<v<h_Q):
\end{equation}
for $k=1$ this is $L_B\ge R_B$ from Lemma~\ref{lem:centre}, and for $k>1$ it is the induction hypothesis. By \eqref{eq:res}, $F(z_P)<P(z_P)$, so $F'(z_P)>0$ and $z_F>z_P$; likewise $z_G>z_Q$ and $h_G\le h_Q$. Put
\[
 Y(s)=P(r_F(s))=s-aR_F(s),\qquad Z(s)=Q(r_G(s))=s-aR_G(s)\in(0,s).
\]
We have to show $Y<Z$. This is clear where $Y=0$. Where $Y>0$, and this persists as $s$ increases, both points lie on the descending branches of $P$ and $Q$, and differentiating with $r_F'=-1/R_F$, $r_G'=-1/R_G$ we get
\[
 Y'=\frac{aR_P(Y)}{s-Y}\ge\phi(s,Y),\qquad Z'=\phi(s,Z),\qquad\phi(s,v)=\frac{aR_Q(v)}{s-v} .
\]
As $s\uparrow h_G$ we have $R_G(s)\to0$ and $R_F(s)\to R_F(h_G)>0$ by Lemma~\ref{lem:peaks}, hence $Y<Z$ near $h_G$. Let $Y(s_0)>0$ and let $s_1\in(s_0,h_G)$ be close to $h_G$. On $[s_0,s_1]$ we have $(Y-Z)'\ge\beta(s)(Y-Z)$ with a continuous function $\beta$, because $R_Q$ is $C^1$ on $(0,h_Q)$. So $(Y-Z)\exp(-\int_{s_0}^s\beta)$ is non-decreasing; it is negative at $s_1$, hence at $s_0$.
\end{proof}

\subsection{Removing a factor, and smoothing}
For $f\in\{F,G\}$ put $H_s(f)=\int_{\{f>s\}}(f')^2\dd x$.

\begin{lemma}\label{lem:cut}
Let $f\in\{F,G\}$, $0<s<h_f$ and $q=f+af'$ as in \eqref{eq:PQ}. Then
\begin{gather}
 J_s(q)=J_s(f)+a^2H_s(f)+K_a(f,s),\label{eq:remove}\\
 K_a(f,s)=\int_0^sT_{s-v}(L_f(v))\dd v-\int_s^{h_f}T_{v-s}(R_f(v))\dd v,\qquad T_\beta(z)=\frac{(az-\beta)_+^2}z .\notag
\end{gather}
For $\beta\ge0$ the function $T_\beta$ is non-decreasing on $(0,\infty)$, and it is strictly increasing where $az>\beta$.
\end{lemma}

\begin{proof}
We have $\int_{\{f>s\}}(q-s)^2=J_s(f)+a^2H_s(f)$, since $2a(f-s)f'$ integrates to zero between the two points at height $s$. Hence
\[
 J_s(q)=J_s(f)+a^2H_s(f)+\int_{\{f\le s\}}(q-s)_+^2-\int_{\{f>s\}}(s-q)_+^2 .
\]
To the first integral only the rising branch contributes, where $q=v+aL_f(v)$ at height $v$ and $\dd x=\dd v/L_f(v)$; to the second only the descending branch, where $q=v-aR_f(v)$. Finally $T_\beta'(z)=a^2-\beta^2/z^2>0$ for $az>\beta$.
\end{proof}

\begin{lemma}\label{lem:heat}
For fixed $s>0$ and $f=F$ or $G$ we have $\partial_tJ_s(f)=-2H_s(f)$ for $t>0$, and as a right derivative at $t=0$.
\end{lemma}

\begin{proof}
For $t>0$ we have $\partial_tf=f''$ in $L^2$. The function $v\mapsto(v-s)_+^2$ has a $2$-Lipschitz derivative, so $\partial_tJ_s(f)=2\int(f-s)_+f''=-2H_s(f)$. As $t\downarrow0$, $f$ and $f'$ converge in $L^2$ to their values at $t=0$, $f$ converges uniformly, and $\{f=s\}$ is a null set at $t=0$. So $H_s(f)$ is right-continuous at $t=0$, and the mean value theorem gives the claim.
\end{proof}

\subsection{Proof of \eqref{eq:J}}
We use induction on $k\ge0$; for $k=0$ we have $F=\check B$, $G=B$ and $J_s(F)=J_s(G)$. Let $k\ge1$, and assume $J_s(P)\ge J_s(Q)$ for all $s,t\ge0$, with $P,Q$ as in \eqref{eq:PQ}. Put
\[
 \mathcal D(s,t)=J_s(F)-J_s(G),\qquad W_f(v)=|\{f>v\}|,\qquad\Delta=W_F-W_G .
\]
We have $\mathcal D(0,t)=0$, because $F*\check F=A*\check A*B*\check B=G*\check G$. By Lemma~\ref{lem:peaks}, $\mathcal D(s,t)>0$ for $h_G\le s<h_F$. Also $|J_s(f)-J_u(f)|\le2|s-u|$, and $|\mathcal D(s,t)|\le2(4\pi t)^{-1/2}$ since $J_s(f)\le\norm f_\infty$. Moreover $F$ and $G$ depend continuously on $t$ in $L^2$, and $\max F,\max G$ do not increase with $t$, so that $\mathcal D(s,t)=0$ for all large $s$. Therefore $\mathcal D$ is continuous on $[0,\infty)^2$, and if it has a negative value, it attains a negative minimum, at a point with $0<s<h_G$. It remains to show the following: \emph{$\mathcal D$ has no global minimum $(s,t)$ with $0<s<h_G$ and $\mathcal D(s,t)\le0$.} This yields first $\mathcal D\ge0$ and then, since any zero with $0<s<h_G$ would be such a minimum, $\mathcal D>0$ for $0<s<h_F$.

Let $(s,t)$ be such a minimum. Since $J_s(f)=2\int_s^\infty(v-s)W_f(v)\dd v$, the conditions in $s$ and $t$, with Lemma~\ref{lem:heat}, are
\begin{equation}\label{eq:mincond}
 \int_s^\infty\Delta(v)\dd v=0,\qquad\Delta(s)\ge0,\qquad H_s(G)-H_s(F)\ge0 .
\end{equation}

\step{The left slopes below $s$.} We claim $L_F(u)\le L_G(u)$ for $0<u<s$. Otherwise $L_F\ge L_G$ on $[s,h_G)$ by Proposition~\ref{prop:left}, and with Proposition~\ref{prop:right}
\[
 \Delta'(v)=\frac1{L_G(v)}+\frac1{R_G(v)}-\frac1{L_F(v)}-\frac1{R_F(v)}>0\qquad(s<v<h_G).
\]
Since $\Delta(s)\ge0$ and $\Delta=W_F>0$ on $[h_G,h_F)$, this contradicts the first condition in \eqref{eq:mincond}.

\step{Conclusion.} In the formula for $K_a$ the first integral for $F$ is at most that for $G$. The second is strictly larger for $F$, by Proposition~\ref{prop:right}, $h_F>h_G$ and the strict monotonicity of $T_{v-s}$ for $v$ slightly larger than $s$. So $K_a(F,s)<K_a(G,s)$, and by \eqref{eq:remove} and \eqref{eq:mincond}
\[
 0\le J_s(P)-J_s(Q)=\mathcal D(s,t)+a^2\bigl(H_s(F)-H_s(G)\bigr)+K_a(F,s)-K_a(G,s)<0 ,
\]
a contradiction. This proves \eqref{eq:J} and Theorem~\ref{thm:blocks}.\qed

\subsection{Proof of Theorem~\ref{thm:threshold}}
For $p\in(1,\infty)\setminus\{2\}$ put $b_p=0$ if $p>2$ and $b_p=1$ if $p<2$. Scaling and integration by parts give
\[
 \int_0^\infty s^{p-3}\bigl((z-s)_+^2-b_pz^2\bigr)\dd s=\frac{2z^p}{p(p-1)(p-2)}\qquad(z\ge0).
\]
The integrand has a fixed sign, so we may integrate over $z=U(x)$ and $z=V(x)$. Since $J_0(U)=J_0(V)$,
\begin{equation}\label{eq:layer}
 \int U^p-\int V^p=\frac{p(p-1)(p-2)}2\int_0^{\max U}s^{p-3}\bigl(J_s(U)-J_s(V)\bigr)\dd s .
\end{equation}
Every $U$ as in Theorem~\ref{thm:threshold} has the form $A*\check C$, and then $V=A*C$. By Theorem~\ref{thm:blocks} the integral in \eqref{eq:layer} is positive.\qed

\section{The second derivative in the split}\label{sec:energy}

Let $h$ be a log-concave density and $0<r<1$. By scaling we may take $w=1$. Put $a=r$, $b=1-r$,
\[
 P_j(x)=\int_0^\infty t^je^{-t}h(x-at)\dd t,\qquad R_j(x)=\int_0^\infty t^je^{-t}h(x+bt)\dd t\qquad(j=0,1,2).
\]
Then $K=h*g_{r,1}=aP_0+bR_0$. Let $N(r)=\int K^p\dd x$. In this section and the next one we assume in addition
\begin{equation}\label{eq:smooth}
 h>0,\qquad h\in C^1(\R),\qquad|h'|\le\Lambda h\ \text{ for some }\Lambda<\infty .
\end{equation}
Integration by parts gives
\begin{equation}\label{eq:resolvent}
 aP_0'=h-P_0,\quad aP_j'=jP_{j-1}-P_j,\qquad bR_0'=R_0-h,\quad bR_j'=R_j-jR_{j-1}\qquad(j=1,2),
\end{equation}
so $K'=R_0-P_0$; moreover $\partial_rK=P_1-R_1$ and $\partial_r^2K=(R_2-P_2)'$. Hence
\begin{align}
 N'(r)&=p\int K^{p-1}(P_1-R_1)\dd x,\label{eq:N1}\\
 N''(r)&=p(p-1)\int K^{p-2}\bigl[(P_1-R_1)^2-(P_0-R_0)(P_2-R_2)\bigr]\dd x .\label{eq:N2}
\end{align}
Define
\[
 M_1=\frac{P_1}{P_0},\quad M_2=\frac{R_1}{R_0},\quad D=M_1-M_2,\quad Q=\frac{P_0R_0}{K^2},\quad z=\frac{P_0-R_0}K=-\frac{K'}K,\quad Y=\frac zQ,
\]
and $H=\frac{P_0}K\bigl(\frac{P_2}{P_0}-M_1^2\bigr)-\frac{R_0}K\bigl(\frac{R_2}{R_0}-M_2^2\bigr)$.

\begin{proposition}\label{prop:energy}
Let $p\ge2$, let $h$ satisfy \eqref{eq:smooth}, and let $N'(r)=0$ for some $r\in(0,1)$. Put
\[
 U(x)=\frac p{K(x)^p}\int_x^\infty QDK^p\dd y .
\]
Then
\begin{gather}
 N''(r)=-(p-1)\int\Omega\,K^p\dd x,\qquad \Omega=H'-2UD'+Y'U^2+pQ(D-YU)^2,\label{eq:energy}\\
 0\le U\le1+\frac{p\,bR_1}K\ \text{ where }P_0\ge R_0,\qquad 0\le U\le1+\frac{p\,aP_1}K\ \text{ where }P_0\le R_0 .\label{eq:cap}
\end{gather}
\end{proposition}

\begin{proof}
Write $\langle\phi\rangle=\int\phi K^p/N(r)$. We first do the computation and then justify the integrations by parts. Since $K'=-zK$, $\int(\phi K^p)'=0$ means $\langle\phi'\rangle=p\langle z\phi\rangle$.

\step{Stationarity.} Let $W=(aP_1+bR_1)/K$ and $\beta=(P_1-R_1)/K$. By \eqref{eq:resolvent} $(KW)'=K(z-\beta)$, and a short calculation with $(aP_0+bR_0)/K=1$ gives $QD=\beta-zW$. Hence $W'=z-QD$. With $\langle z\rangle=0$ we get $\langle QD\rangle=-\langle W'\rangle=-p\langle zW\rangle$. By \eqref{eq:N1} $\langle\beta\rangle=0$, so also $\langle QD\rangle=-\langle zW\rangle$. As $p\ne1$, $\langle zW\rangle=\langle QD\rangle=0$.

\step{The identity.} Inserting the definitions one finds that the bracket in \eqref{eq:N2} is $K^2(QD^2-zH)$, so $N''=p(p-1)N\langle QD^2-zH\rangle$. We have $U'=p(zU-QD)$ and therefore
\[
 \langle H'\rangle=p\langle zH\rangle,\qquad\langle UD'\rangle=p\langle QD^2\rangle,\qquad
 \langle Y'U^2\rangle=-p\langle zYU^2\rangle+2p\langle zDU\rangle .
\]
Expanding the square in $\Omega$ with $QY=z$ gives $\langle\Omega\rangle=p\langle zH-QD^2\rangle$, which is \eqref{eq:energy}.

\step{Monotonicity.} By \eqref{eq:resolvent}
\begin{equation}\label{eq:derivs}
\begin{gathered}
 z'=\frac1{ab}\Bigl(\frac hK-Q\Bigr),\qquad Y'=\frac{z'(1+abz^2)}{Q^2},\qquad
 D'=\frac1a\Bigl(1-\frac{hP_1}{P_0^2}\Bigr)+\frac1b\Bigl(1-\frac{hR_1}{R_0^2}\Bigr),\\
 H'=z'(bM_1^2+aM_2^2)+Q\Bigl(\frac{2M_1^2-P_2/P_0}a+\frac{2M_2^2-R_2/R_0}b\Bigr),
\end{gathered}
\end{equation}
where the two terms of $D'$ are $M_1'$ and $-M_2'$. Since $K$ is log-concave, $z'\ge0$. A log-concave probability density on $[0,\infty)$ with value $\gamma>0$ at $0$ has mean at most $1/\gamma$, since its survival function is log-concave with slope $-\gamma$ at $0$. Applied to $e^{-t}h(x-at)/P_0(x)$ and $e^{-t}h(x+bt)/R_0(x)$, this gives $hP_1\le P_0^2$ and $hR_1\le R_0^2$. Thus $M_1$ and $-M_2$ are non-decreasing, and so is $D$.

\step{The bounds for $U$.} Since $\langle QD\rangle=0$ and $D$ is non-decreasing, $U\ge0$. Differentiation shows that
\[
 U=1+pW-\frac{p^2}{K^p}\int_x^\infty zWK^p\dd y .
\]
Let $z(x)\ge0$. For $y\ge x$ we have $z(y)\ge0$ and, as $P_0/K=1+bz$ and $M_1$ are non-decreasing, $W(y)\ge aP_1(y)/K(y)\ge aP_1(x)/K(x)$. Since $p\int_x^\infty zK^p=K(x)^p$, we get $U(x)\le1+pW(x)-p\,aP_1(x)/K(x)$. The other bound follows by reflection.

\step{Boundary terms.} By \eqref{eq:smooth} $P_0,R_0,K\ge h/(1+\Lambda)$, so $z,z'$ and $W'$ are bounded. By \eqref{eq:derivs} $0\le M_1'\le1/a$ and $0\le-M_2'\le1/b$, so $M_1,M_2,D,W$ grow at most linearly, and $H=O(1+x^2)$, because the variance of a log-concave law on $[0,\infty)$ is at most the square of its mean. The function $QK^p=P_0R_0K^{p-2}$ is integrable and log-concave as $p\ge2$, hence decays exponentially, and $\int_x^\infty QK^p|D|\dd y=O((1+x)\,Q(x)K(x)^p)$ as $x\to+\infty$. With $\langle QD\rangle=0$ the same holds at $-\infty$, so $U=O(Q(1+|x|))$. Consequently $HK^p$, $WK^p$, $UDK^p$ and $YU^2K^p=zU^2K^p/Q$ tend to zero at $\pm\infty$, and all integrals converge.
\end{proof}

\section{Two laws on the half-line}\label{sec:scalar}

To prove $N''(r)<0$ at critical points it suffices, by Proposition~\ref{prop:energy}, to show $\Omega>0$ at every point for all $U$ satisfying \eqref{eq:cap}. Fix $x$, put $\sigma=h'(x)/h(x)$, and consider the weights $e^{-t}h(x-at)/h(x)\le e^{-(1+a\sigma)t}$ and $e^{-t}h(x+bt)/h(x)\le e^{-(1-b\sigma)t}$. Their masses are $P_0/h$ and $R_0/h$. Rescaling $t$ by the mass turns them into probability densities with value $1$ at $0$.

\subsection{Moments}

\begin{definition}
We call $(u,A,V)$ \emph{admissible} if $A$ and $V$ are the mean and the variance of a positive continuous log-concave density $\rho$ on $[0,\infty)$ with $\rho(0)=1$ and $\rho(t)\le e^{-ut}$.
\end{definition}

For $u\le1$, $u<1$ in the second case, let
\[
 J(u)=\int_0^1\frac{v(1-v)}{1-uv}\dd v,\qquad\tau(u)=\int_0^1\frac v{1-uv}\dd v=\frac{\frac12-uJ(u)}{1-u} .
\]

\begin{lemma}\label{lem:moments}
Let $(u,A,V)$ be admissible. Then $u\le1$ and $A\le1$, and $u=1$ implies $A=V=1$. If $u<1$, then
\begin{align}
 A&>\tfrac12+uJ(u),\label{eq:m1}\\
 V&\le2A-1-\frac{(1-A)^2}{1-u}+2(1-u)J(u),\label{eq:m2}\\
 V&\le A^2-c\,\frac{(1-A)^2}{1-u}\quad\text{for every }c\le1\text{ with }2J(u)\le(2-u-c)\,\tau(u)^2,\label{eq:m3}\\
 uV&<A^2-\frac{(1-A)^2}{1-u}\quad\text{if }u>0 .\label{eq:m4}
\end{align}
\end{lemma}

The bounds \eqref{eq:m1} and \eqref{eq:m2} are contained in \cite[Lemma~7.1]{Donie}; we give a common proof of all four.

\begin{proof}
Integrating $\rho(t)\le e^{-ut}$ gives $u\le1$, with $\rho(t)=e^{-t}$ if $u=1$; and $A\le1$ as in the proof of Proposition~\ref{prop:energy}. Let $u<1$ and $L=1-u$.

\step{Extremal laws.} For $0\le y\le1$ let $\rho_y(t)=e^{-ut}$ on $[0,t_y]$ and $\rho_y(t)=e^{-ut_y}e^{-(t-t_y)/y}$ for $t>t_y$, where $t_y$ is chosen so that $\int\rho_y=1$, that is, $e^{-ut_y}(1-uy)=L$. (For $y=0$ the law stops at $t_0$, and for $u=0$ formulas are understood as limits.) Let $A_y,V_y$ be its mean and variance. If $A_y=A$, then $V\le V_y$: indeed $\rho\le\rho_y$ on $[0,t_y]$, and since $\log\rho$ is concave while $\log\rho_y$ is affine on $(t_y,\infty)$, the set where $\rho>\rho_y$ is an interval $(t',t'')$. Hence $\int(\rho-\rho_y)(t-t')(t-t'')\dd t\le0$, and mass and mean of the two laws agree.

\step{Parametrisation.} Let $q(y)=\int_y^1\frac v{1-uv}\dd v$. The three moment equations for $\rho_y$ are $e^{-ut_y}(1-uy)=L$, $(t_y+y)L=1-uA_y$ and $u(V_y+A_y^2)+L\bigl((t_y+y)^2+y^2\bigr)=2A_y$. They give
\begin{equation}\label{eq:param}
 1-A_y=Lq(y),\qquad \frac uL\,(A_y^2-V_y)=y^2-1+2Lq(y)+u(2-u)q(y)^2 .
\end{equation}
So $A_y$ increases from $1-L\tau(u)=\frac12+uJ(u)$ to $1$. The mean of $\rho$ is larger than $A_0$, because $\rho\le e^{-ut}$ is not the law stopped at $t_0$. This is \eqref{eq:m1}, and it shows that $A=A_y$ for some $y\in(0,1]$. It remains to prove the other bounds for $V_y$.

\step{The bounds.} Write $q=q(y)$ and note $q'=-y/(1-uy)$. By \eqref{eq:param}
\[
 A_y^2-\frac{(1-A_y)^2}L-uV_y=Ly^2>0 ,
\]
which is \eqref{eq:m4}. Next,
\[
 \frac1L\Bigl(2A_y-1-\frac{(1-A_y)^2}L+2LJ(u)-V_y\Bigr)=\frac{y^2-1+2Lq}u+2J(u)
\]
vanishes at $y=0$ and has derivative $2y(1-y)/(1-uy)\ge0$; this is \eqref{eq:m2}. Finally
\[
 \psi(y)=\frac1L\Bigl(A_y^2-\frac cL(1-A_y)^2-V_y\Bigr)=\frac{y^2-1+2Lq+u(2-u-c)q^2}u
\]
satisfies $\psi(1)=0$, $\psi(0)=(2-u-c)\tau(u)^2-2J(u)\ge0$ and $\psi'(y)=\frac{2y}{1-uy}k(y)$ with $k(y)=1-y-(2-u-c)q(y)$. The function $k$ is convex with $k(1)=0$ and $k'(1)=(1-c)/(1-u)\ge0$. So $k$ changes sign at most once, from $+$ to $-$, and $\psi\ge\min\{\psi(0),\psi(1)\}\ge0$. This is \eqref{eq:m3}.
\end{proof}

\subsection{The scalar inequality}
For $0<m<1$ and $x>0$ put
\begin{equation}\label{eq:B}
 \mathcal B_m(A,V;x)=\frac{A^2-mV}{x^3}-\frac{2(1-A)}x+(1-m)x .
\end{equation}

\begin{theorem}\label{thm:scalar}
Let $p\ge2$, $0<m<1$, and let $(u_1,A_1,V_1)$ and $(u_2,A_2,V_2)$ be admissible. Let $\lambda_1,\lambda_2>0$ with $\lambda_1+\lambda_2=1$ and $\lambda_1u_1+\lambda_2u_2=m$, and let $x_1,x_2>0$ satisfy
\begin{equation}\label{eq:capx}
 m\,x_1x_2\le1+p\,m\min\Bigl\{\frac{x_1}{x_2},\frac{x_2}{x_1}\Bigr\} .
\end{equation}
Then
\begin{multline}\label{eq:Theta}
 \Theta=\lambda_1\mathcal B_m(A_1,V_1;x_1)+\lambda_2\mathcal B_m(A_2,V_2;x_2)\\
 +\frac{\lambda_1\lambda_2\,p\,m}{\lambda_1x_2+\lambda_2x_1}\Bigl(x_1+\frac{A_1}{x_1}-x_2-\frac{A_2}{x_2}\Bigr)^2>0 .
\end{multline}
\end{theorem}

\begin{proposition}\label{prop:second}
Let $p\ge2$, let $h$ satisfy \eqref{eq:smooth}, and let $N'(r)=0$ for some $r\in(0,1)$. Then $N''(r)<0$.
\end{proposition}

\begin{proof}[Proof, given Theorem~\ref{thm:scalar}]
Fix $x$ and $\sigma=h'(x)/h(x)$. The two laws described above are admissible with
\begin{align*}
 u_1&=(1+a\sigma)\frac{P_0}h,& A_1&=\frac{hP_1}{P_0^2},& V_1&=\frac{h^2P_2}{P_0^3}-A_1^2,\\
 u_2&=(1-b\sigma)\frac{R_0}h,& A_2&=\frac{hR_1}{R_0^2},& V_2&=\frac{h^2R_2}{R_0^3}-A_2^2 .
\end{align*}
Put $d_1=R_0/K$, $d_2=P_0/K$, $m=P_0R_0/(hK)$, $\lambda_1=bd_1$, $\lambda_2=ad_2$. Then $\lambda_1+\lambda_2=1$ and $\lambda_1u_1+\lambda_2u_2=m$. So $m\le1$, and $m=1$ would force $u_1=u_2=1$; then both laws are exponential and $\log h$ is affine on $\R$, which is impossible. Hence $0<m<1$. If $U>0$, write $U=m\,d_1d_2\,s^2$ with $s>0$ and $x_i=d_is$. Substituting the definitions one obtains
\begin{equation}\label{eq:OmTheta}
 \Omega=\frac{m\,d_1d_2}{ab}\,s^3\,\Theta .
\end{equation}
Since $U=m\,x_1x_2$, $bA_2\le1$ and $aA_1\le1$, the bounds \eqref{eq:cap} imply \eqref{eq:capx}, so $\Omega>0$ by Theorem~\ref{thm:scalar}. If $U=0$, then
\[
 \Omega=\frac{m\,d_1d_2}{ab}\Bigl(\frac{b(A_1^2-mV_1)}{d_1^2}+\frac{a(A_2^2-mV_2)}{d_2^2}\Bigr)+pQD^2>0 ,
\]
because $V_i\le A_i^2$ and $m<1$. Now \eqref{eq:energy} gives $N''(r)<0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:scalar}}\label{ss:computer}
We describe the reductions in full and the computer-assisted part in outline; the complete proof is the Lean theorem \texttt{Renyi.Poly.scalar\_pos}. The difficulty is that \eqref{eq:Theta} is sharp: for the stopped laws with $u_1=u_2=m$ and $y=0$ in the notation of Lemma~\ref{lem:moments}, and for $x_1=x_2=\sqrt{\tau(m)}$, one has $\Theta=0$. These laws are limits of admissible ones, and they correspond to a uniform density $h$. The expressions below therefore vanish to second order at such points, and this has to be removed algebraically before numerical enclosures are of any use.

\step{Range $0<m\le\frac{19}{20}$.} Here the two sides decouple. We claim that for every admissible $(u,A,V)$ and $x>0$
\begin{equation}\label{eq:oneside}
 \mathcal B_m(A,V;x)>\kappa_m(u-m),\qquad\kappa_m=\frac{m\,\tau(m)^2+2J(m)}{\tau(m)^{3/2}} .
\end{equation}
Since $\lambda_1(u_1-m)+\lambda_2(u_2-m)=0$, \eqref{eq:oneside} implies $\Theta>0$, without \eqref{eq:capx}. To prove \eqref{eq:oneside} put $\xi=x^2$. Inserting \eqref{eq:m2} and \eqref{eq:m1} and completing a square gives for $u<1$ and every multiplier $\theta\le1-m+\xi$
\begin{multline}\label{eq:mult}
 x^3\mathcal B_m(A,V;x)\ \ge\ \theta-\xi+(1-m)\xi^2-\frac{(1-u)\theta^2}{1-(u-m)}\\
 +2J(u)\bigl(u(\xi-\theta)+u-m\bigr)=:\mathcal E(\theta).
\end{multline}
For $u=m$ and $\theta=\tau(m)$ we have $\mathcal E=(1-m)(\xi-\tau(m))^2$. In general we choose $\theta=\tau(m)+\frac{u-m}{1-m}\bigl(2J(m)-(1-m)\tau(m)\bigr)$ for $u>m$ and a similar linear function of $\frac{m-u}{1-u}$ for $u<m$. Then $\mathcal E(\theta)-\kappa_m(u-m)x^3$ is $(1-m)(\xi-\tau(m))^2$ plus $u-m$ times an explicit expression that vanishes at $u=m$, $\xi=\tau(m)$; this is what determines $\kappa_m$. Away from that point we also use the multipliers $\theta=\xi$, $\theta=\xi+(u-m)/u$ and $\theta=1-m+\xi$, and for $u<m$ the bound \eqref{eq:m3} with $c=(6+u)/9$ if $u\ge0$ and $c=(6-5u)/(3-2u)^2$ if $u\le0$.
The function $J(u)$ is replaced by rational bounds in terms of $J(m)$, $J'(m)$ and $k_m=\int_0^1v^3(1-v)(1-mv)^{-3}\dd v$, namely
\begin{gather*}
 k_m(u-m)^2\le J(u)-J(m)-(u-m)J'(m)\le\tfrac{1-m}{1-u}\,k_m(u-m)^2\qquad(u>m),\\
 \frac{J(m)^2}{J(m)+(m-u)J'(m)}\le J(u)\le J(m)-\frac{(m-u)J'(m)^2}{J'(m)+(m-u)k_m}\qquad(u<m),
\end{gather*}
and by $J(u)\le1/(6-2u)$ for $u\le0$. What remains is the positivity, on the unit square, of finitely many explicit polynomials in two variables whose coefficients are polynomials in $m,J(m),\tau(m),J'(m),k_m$. We divide $(0,\frac{19}{20}]$ into $(0,\frac1{16}]$ and $59$ further intervals, enclose $J(m),J'(m),k_m$ on each of them by partial sums of their power series, and verify the inequalities on a subdivision of the square into boxes, $308$ for the first interval and $18\,868$ for the others.

\step{Range $\frac{19}{20}\le m<1$.} Assume $u_2<m<u_1$; the case $u_1=u_2=m$ is immediate from \eqref{eq:m4}. For $u>0$ put
\begin{gather*}
 g(x)=mx+\frac{1-2(1-m)x^2}{mx^3},\\
 G_\theta(u,x)=x+\frac2{ux}-\frac{1-2(1-m)x^2}{mux^3}-\frac{(1-u)\,ux}{4\,(m+(1-u)(u-m))}\Bigl(2-\theta+\frac2{ux^2}\Bigr)^2 .
\end{gather*}
If $u_2>0$ and $m+(1-u_2)(u_2-m)>0$, then inserting \eqref{eq:m4} and completing two squares, one on each side, and a third one with the last term of \eqref{eq:Theta}, gives for every $\theta\in\R$
\begin{equation}\label{eq:Ktheta}
\begin{aligned}
 \frac\Theta{\lambda_1\lambda_2(u_1-u_2)}\ \ge\ g(x_1)&-g(x_2)+\theta\Bigl(mx_2+\frac1{x_2}-mx_1-\frac1{x_1}\Bigr)\\
 &+(u_1-m)\Bigl(G_\theta(u_1,x_1)-\theta x_1-\frac{\theta^2x_1}{4pm}\Bigr)\\
 &+(m-u_2)\Bigl(G_\theta(u_2,x_2)-\theta x_2-\frac{\theta^2x_2}{4pm}\Bigr).
\end{aligned}
\end{equation}
Unless $u_2>\frac78$, $x_2^2>\frac{3969}{2500}$ and $(1-u_2)x_2^2<1$, the sides decouple again, with $\frac32$ in place of $\kappa_m$. (This uses \eqref{eq:m3} with suitable constants $c$.) In the remaining case we use the coordinates $x_1/x_2$ and $1/x_2^2$ in \eqref{eq:Ktheta}, with $\theta=2$ for $x_1/x_2\le\frac7{10}$, $\theta=0$ for $x_1/x_2\ge\frac65$, and in between either $\theta=0$ or a value depending on the coordinates; here \eqref{eq:capx} is needed. The resulting polynomial inequalities are verified on $163$ boxes.

\step{The verification.} The computations are part of the formal proof. Polynomials are evaluated on a box by first-order affine arithmetic on integers, with an explicit bound for the rounding errors. The soundness of this procedure is a Lean theorem, and the evaluation is carried out by the Lean kernel itself, without compiled code and without additional axioms. We do not know a proof of Theorem~\ref{thm:scalar} without a computer.

\section{Proofs of Theorem~\ref{thm:end} and Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:end}]
We may take $w=1$. Put $N(r)=\int(h*g_{r,1})^p$ for an arbitrary log-concave density $h$.

\step{Quasi-concavity.} For $\varepsilon>0$ the density $h_\varepsilon=h*g_{1/2,\varepsilon}$ is log-concave and positive, and as $g_{1/2,\varepsilon}(x)=\varepsilon^{-1}e^{-2|x|/\varepsilon}$ is Lipschitz with $|g_{1/2,\varepsilon}'|=\frac2\varepsilon g_{1/2,\varepsilon}$ almost everywhere, $h_\varepsilon$ satisfies \eqref{eq:smooth}. Let $N_\varepsilon$ be the function $N$ for $h_\varepsilon$. It is continuous on $[0,1]$ and $C^2$ on $(0,1)$, and by Proposition~\ref{prop:second} all its critical points in $(0,1)$ are strict local maxima. So there is at most one of them, and $N_\varepsilon$ is quasi-concave. As $\varepsilon\to0$, $N_\varepsilon\to N$ pointwise, hence $N$ is quasi-concave.

\step{Strictness.} We show
\begin{equation}\label{eq:endslope}
 \lim_{r\uparrow1}\frac{N(1)-N(r)}{1-r}<0 ,
\end{equation}
that is, $N$ increases when we move from $r=1$ into the interval. The functions $P_j,R_j$ have a common exponential envelope for $r\in[\frac12,1]$ and converge almost everywhere as $r\uparrow1$, so by \eqref{eq:N1}, which holds for all $h$, the limit in \eqref{eq:endslope} equals $p\int K^{p-1}(P_1-R_1)$ at $r=1$. There $K=P_0=e_1*h$, $P_1=e_1*e_1*h=e_1*K$ and $R_1=h=K+K'$ almost everywhere. Since $\int K^{p-1}K'=0$, the limit is
\[
 p\int K^{p-1}(e_1*K-K)\dd x\ \le\ p\,\norm K_p^{p-1}\bigl(\norm{e_1*K}_p-\norm K_p\bigr)<0
\]
by H\"older's inequality and the strict convexity of the norm. By reflection $N$ also increases when we move from $r=0$ into the interval. Given $0<r<1$ we can thus choose $0<\alpha<r<\beta<1$ with $N(\alpha)>N(0)$ and $N(\beta)>N(1)$, and quasi-concavity gives $N(r)\ge\min\{N(\alpha),N(\beta)\}>\min\{N(0),N(1)\}$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:main}, and of the equality cases for $p>2$]
For $n=1$ both sides of \eqref{eq:main} are equal by definition. Let $n\ge2$ and let $m_*=\norm{e_{w_1}*\dots*e_{w_n}}_p^p$. Recall \eqref{eq:Fdef} and \eqref{eq:allred}. For fixed $r_j$, $j\ne i$, the convolution of the corresponding factors is a log-concave density, and Theorem~\ref{thm:end} shows that $\mathcal N$ does not increase if $r_i$ is replaced by a suitable element of $\{0,1\}$. After $n$ steps all splits are in $\{0,1\}$, and Theorem~\ref{thm:threshold} gives $\mathcal N\ge m_*$ on $[0,1]^n$. With \eqref{eq:allred} this proves \eqref{eq:main}.

Let $p>2$ and suppose that equality holds in \eqref{eq:main}. Then $\mathcal N=m_*$ almost everywhere with respect to $\nu_1\otimes\dots\otimes\nu_n$. If some $r_i\in(0,1)$, then $\mathcal N(r_1,\dots,r_n)>m_*$ by the strict inequality in Theorem~\ref{thm:end}. If all $r_i\in\{0,1\}$ and both values occur, then $\mathcal N(r_1,\dots,r_n)>m_*$ by Theorem~\ref{thm:threshold}. So the product measure $\nu_1\otimes\dots\otimes\nu_n$ is concentrated on the two points $(0,\dots,0)$ and $(1,\dots,1)$. Since $n\ge2$, it is concentrated on one of them. By the last statement of Proposition~\ref{prop:reduction} the $f_i$ are translates of the $e_{w_i}$, or of the $\check e_{w_i}$. The converse is clear.
\end{proof}

\section{The order two}\label{sec:two}

For $p=2$ there is a short independent proof of \eqref{eq:main}, which also gives the cases of equality.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $p=2$]
Put $F_i=f_i*\check f_i$. This is an even log-concave density with $F_i(0)=\norm{f_i}_2^2=1/(2w_i)$, and $\norm{f_1*\dots*f_n}_2^2=(F_1*\dots*F_n)(0)$. For $f_i=e_{w_i}$ and for $f_i=\check e_{w_i}$ it is the same function $\mathcal L_i(x)=\frac1{2w_i}e^{-|x|/w_i}$.

By log-concavity $F_i(x+v)F_i(0)\le F_i(x)F_i(v)$ for $x,v\ge0$. Integrating over $v>0$ we see that $S_i(x)=\int_x^\infty F_i$ satisfies $S_i\le w_iF_i=-w_iS_i'$, hence $\int_{|y|>x}F_i\le e^{-x/w_i}=\int_{|y|>x}\mathcal L_i$. So for every even function $G$ that is non-increasing on $[0,\infty)$
\[
 \int F_iG-\int\mathcal L_iG=\int_0^\infty\Bigl(\int_{|y|\le x}(F_i-\mathcal L_i)\dd y\Bigr)\bigl(-\mathrm dG(x)\bigr)\ge0 .
\]
Using this with the convolution of the other factors as $G$, we may replace $F_1,\dots,F_n$ by $\mathcal L_1,\dots,\mathcal L_n$ one after the other, and \eqref{eq:main} follows.

Let $n\ge2$ and let equality hold. Fix $i$ and replace $F_i$ last. Then $G$ is a convolution of functions $\mathcal L_j$, hence strictly decreasing on $[0,\infty)$, and equality in the last step gives $F_i=\mathcal L_i$. We claim that $f_i$ is a translate of $e_{w_i}$ or $\check e_{w_i}$. Being bounded and unimodal, $f_i$ has bounded variation and is locally Lipschitz on the interior of its support, with at most two jumps at the ends, so
\[
 F_i(0)-F_i(x)=\tfrac12\int(f_i(y+x)-f_i(y))^2\dd y=\tfrac x2\sum(\text{jumps of }f_i)^2+o(x)\qquad(x\downarrow0).
\]
For $F_i=\mathcal L_i$ the left side is $x/(2w_i^2)+o(x)$, so the squares of the jumps add up to $w_i^{-2}$. If there were two jumps, $f_i$ and $F_i$ would have compact support. So there is one jump, of size $1/w_i$. As $\norm{f_i}_\infty\le1/w_i$ by the inequality $2\int f^2\ge\norm f_\infty$ from the introduction, we may assume after a translation and a reflection that $f_i$ vanishes on $(-\infty,0)$, that $f_i(0+)=1/w_i=\norm{f_i}_\infty$, and that $f_i$ is non-increasing on $(0,\infty)$. Log-concavity gives $\frac1{w_i}\int_x^\infty f_i\le f_i(x)$ for $x>0$. Multiplying by $f_i(x)$ and integrating we obtain $\frac1{2w_i}\le\int f_i^2=\frac1{2w_i}$. Hence $f_i(x)=\frac1{w_i}\int_x^\infty f_i$ for all $x>0$, and $f_i=e_{w_i}$. Conversely, all choices of translations and orientations give the same $F_i=\mathcal L_i$.
\end{proof}

\section{Obstructions}\label{sec:limits}

The proofs above are longer than one might hope. The following examples show that several more direct arguments fail.

\subsection{Reversing one factor at a time}
Following \cite{Donie} we say that a continuous unimodal density $\Phi$ has \emph{property} (R) if the midpoints of its superlevel intervals move to the right as the level decreases, equivalently, if for no $d$ does $D_d\Phi(u)$ pass from a positive to a negative value as $u>0$ increases.

\begin{lemma}\label{lem:flip}
Let $p\ge2$, let $H$ be a convolution of densities $e_w$ and $\check e_w$, and let $a>0$. If $\Phi=H*e_a*\check e_a$ has property \textup{(R)}, then $\norm{H*\check e_a}_p\ge\norm{H*e_a}_p$.
\end{lemma}

\begin{proof}
We have $H*\check e_a=\Phi+a\Phi'$ and $H*e_a=\Phi-a\Phi'$. Put $\xi_s(y)=\bigl((s+y)^p-(s-y)^p\bigr)/y$. Integrating over the two branches of $\Phi$ we get
\[
 \int(\Phi+a\Phi')^p-(\Phi-a\Phi')^p\dd x=a\int_0^{\max\Phi}\bigl[\xi_s(aL_\Phi(s))-\xi_s(aR_\Phi(s))\bigr]\dd s .
\]
Here $aL_\Phi,aR_\Phi\le s$. By the trapezoidal rule for the convex function $v\mapsto v^{p-1}$, $\xi_s$ is non-decreasing on $(0,s]$. Property (R) means $L_\Phi\ge R_\Phi$.
\end{proof}

Lemma~\ref{lem:flip} can be used to turn negative factors into positive ones as long as they can be matched to larger positive ones, and this gives $\norm U_p\ge\norm V_p$ in Theorem~\ref{thm:threshold} for $n\le5$ and $p\ge2$. It is not sufficient in general. We denote a product of densities $e_w$ and $\check e_w$ by the list of its signed scales.

\begin{proposition}\label{prop:flip}
For the list $(6,6,-5.9,-5.9,-5.9,-5.9)$ no single reversal is justified by Lemma~\ref{lem:flip}: if a negative factor is reversed, the corresponding $\Phi$ does not have property \textup{(R)}; if a positive factor is reversed, the reflection of the corresponding $\Phi$ does not have property \textup{(R)}.
\end{proposition}

\begin{proof}
Let $\Phi$ have property (R) and mean $\mu$. Then $D_\mu\Phi$ changes sign at most once on $(0,\infty)$, from $-$ to $+$, and $\int_0^\infty uD_\mu\Phi(u)\dd u=0$. Hence $\int_0^\infty u^3D_\mu\Phi(u)\dd u\ge0$, that is, the third central moment is non-negative. For independent summands third central moments add, and that of a signed exponential of scale $s$ is $2s^3$. Reversing a factor $-5.9$ leads to $\Phi$ with the list $(6,6,5.9,-5.9,-5.9,-5.9,-5.9)$ and third central moment $2(2\cdot6^3-3\cdot5.9^3)<0$.

Reversing a factor $6$ leads to $\Phi$ with the list $(6,6,-6,-5.9,-5.9,-5.9,-5.9)$. By partial fractions $\Phi(x)\sim cxe^{-x/6}$ as $x\to\infty$ and $\Phi(x)\sim c'e^{x/6}$ as $x\to-\infty$ with $c,c'>0$. So $D_\mu\Phi(u)>0$ for large $u$. If the reflection of $\Phi$ had property (R), $D_\mu\Phi$ could not pass from negative to positive values, so $D_\mu\Phi\ge0$ on $(0,\infty)$, which contradicts $\int_0^\infty uD_\mu\Phi(u)\dd u=0$.
\end{proof}

Theorem~\ref{thm:blocks} compares the two blocks in one step and covers this list as well.

\subsection{Concavity in the split}
For $p=2$ the function $r\mapsto\norm{h*g_{r,1}}_2^2=\int(h*\check h)(g_{r,1}*\check g_{r,1})$ is even concave. Indeed $h*\check h$ is a mixture of indicator functions of intervals $[-x,x]$, and the mass of $g_{r,1}*\check g_{r,1}$ outside $[-x,x]$ is $\int_0^1\mu'\bigl((1-v)(1-r)+vr\bigr)\dd v$ with $\mu(\rho)=\rho^2e^{-x/\rho}$; this is convex in $r$ because $\mu'''(\rho)=x^3\rho^{-4}e^{-x/\rho}>0$. Such a strong property does not extend to all $p$.

\begin{proposition}\label{prop:concave}
Let $h=e_1$ and $N(r)=\int(e_1*g_{r,1})^5$. Then $N''(r)/(5N(r))\to\frac1{25}$ as $r\uparrow1$. In particular $r\mapsto\norm{h*g_{r,1}}_5^5$ is not concave on $[0,1]$. On the other hand $(\log\norm{h*g_{r,1}}_5)''\to-\frac{19}{25}$.
\end{proposition}

\begin{proof}
By smoothing, \eqref{eq:N2} holds for every log-concave $h$. At $r=1$ we have for $x>0$ that $P_j=\frac{x^{j+1}}{j+1}e^{-x}$ and $R_j=j!\,e^{-x}$, so $K=xe^{-x}$, and the bracket in \eqref{eq:N2} divided by $K^2$ is
\[
 \frac1{x^2}\Bigl[\Bigl(\frac{x^2}2-1\Bigr)^2-(x-1)\Bigl(\frac{x^3}3-2\Bigr)\Bigr]=-\frac{x^2}{12}+\frac x3-1+\frac2x-\frac1{x^2} .
\]
By dominated convergence in \eqref{eq:N1} and \eqref{eq:N2} the limits are integrals with respect to $K^5/\int K^5$, the Gamma law of shape $6$ and rate $5$, for which $x^2,x,x^{-1},x^{-2}$ have the means $\frac{42}{25},\frac65,1,\frac54$. Thus $N''/(5N)\to4\cdot\frac1{100}=\frac1{25}$. Moreover $N'/(5N)\to\E(\frac x2-\frac1x)=-\frac25$, and $(\log\norm{h*g_{r,1}}_5)''=\frac{N''}{5N}-5\bigl(\frac{N'}{5N}\bigr)^2\to\frac1{25}-\frac45$.
\end{proof}

\subsection{Marginals of planar densities}
If $X\sim h$ and $E,E'$ are independent standard exponential variables, then $h*g_{r,1}$ is the density of $(X-E')+r(E+E')$. So Theorem~\ref{thm:end} concerns the marginals of one log-concave density in the plane along a segment of directions. It is not a general property of such marginals.

\begin{proposition}\label{prop:planar}
Let $\Omega_0(\tau,v)=\exp(-\max\{-v,\,v+2|\tau|\})$, an integrable log-concave function on $\R^2$, and let $k_r(y)=\int\Omega_0(\tau,y-r\tau)\dd\tau$ be, up to normalisation, the density of $V+r\mathcal T$ if $(\mathcal T,V)$ has density proportional to $\Omega_0$. Then
\[
 \norm{k_0}_\infty=2e^{-1/2}<\tfrac43\le\min\{\norm{k_1}_\infty,\norm{k_{-1}}_\infty\} .
\]
Hence $r\mapsto\norm{k_r}_p$ is not quasi-concave on $[-1,1]$ for $p=\infty$ and for all sufficiently large finite $p$.
\end{proposition}

\begin{proof}
For $y\le0$ we get $k_0(y)=(1-2y)e^y$, with maximum $2e^{-1/2}$ at $y=-\frac12$, and $k_0(y)=e^{-y}$ for $y\ge0$. Further $k_{\pm1}(0)=\int_0^\infty e^{-\tau}\dd\tau+\int_0^\infty e^{-3\tau}\dd\tau=\frac43$. Finally $\norm{k_r}_p\to\norm{k_r}_\infty$ as $p\to\infty$.
\end{proof}

So the special form of the plane density must be used. For $p=2$ quasi-concavity does hold for all planar log-concave densities, by Ball's extension of Busemann's theorem \cite{Ball}, applied to the even log-concave density of the difference of two independent copies.

\subsection{The bound for $U$}
In \eqref{eq:energy} it is tempting to minimise the quadratic $U\mapsto\Omega$ over all real $U$. This is not possible. For $0<a<1$, $p\ge2$, $c=\frac1{2p}$ and $\varepsilon=e^{-T}$ consider $h$ proportional to $e^{-c\varepsilon x}$ on $[-10T,\,bT/(1+bc\varepsilon)]$ and $x=0$. Write $\Omega=\mathsf a-2\mathsf bU+\mathsf cU^2$. Then
\[
 \mathsf a\mathsf c-\mathsf b^2=\frac{\varepsilon^3}b\Bigl[p\bigl((T-2)c-1\bigr)^2-(T^2-2T-2)c+2T\Bigr]+O\bigl((1+T^2)\varepsilon^4\bigr),
\]
and the bracket is asymptotic to $-T^2/(4p)$. So $\Omega$ is negative for suitable $U$ if $T$ is large, and this persists after a slight smoothing of $h$. The minimiser is $U=\mathsf b/\mathsf c\approx T-1$, which violates \eqref{eq:cap}.

\section{The formal proof}\label{sec:formal}

The inequality \eqref{eq:main} has been formalised in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib}, on top of the development accompanying \cite{Donie}. Densities are functions $\R\to\R$; \texttt{LCDensity f} states that $f\ge0$, $\int f=1$ and $f(x)^af(y)^b\le f(ax+by)$ for $a,b\ge0$, $a+b=1$. The main statement reads
{\small
\begin{verbatim}
theorem reverse_renyi (hp : 2 ≤ p) (hn : 0 < n) (f : Fin n → ℝ → ℝ)
    (hf : ∀ i, LCDensity (f i)) (M : Fin n → ℝ) (hM : ∀ i, 0 < M i)
    (hm : ∀ i, eLpNorm (expD (M i)) (ENNReal.ofReal p) volume
             = eLpNorm (f i) (ENNReal.ofReal p) volume) :
    eLpNorm (convL (List.ofFn fun i => expD (M i))) (ENNReal.ofReal p) volume
      ≤ eLpNorm (convL (List.ofFn f)) (ENNReal.ofReal p) volume
\end{verbatim}
}
\noindent where \texttt{expD M} is $e_{1/M}$ and \texttt{convL} is the convolution of a list. Table~\ref{tab:formal} gives the correspondence.

\begin{table}[ht]
\small
\begin{tabular}{@{}lll@{}}
\toprule
statement & Lean name (namespace \texttt{Renyi}) & module\\
\midrule
\eqref{eq:main}; entropy form & \texttt{reverse\_renyi}; \texttt{reverse\_renyi\_ent} & \texttt{Main}\\
existence of the $w_i$ & \texttt{rate\_exists} & \texttt{Two}\\
Proposition~\ref{prop:reduction} (second inequality in \eqref{eq:allred}) & \texttt{step\_one}; \texttt{step\_list} & \texttt{StepLim}\\
Theorem~\ref{thm:blocks}, with $\ge$ and $t>0$ & \texttt{blocks} & \texttt{Blocks}\\
Theorem~\ref{thm:threshold}, $p\ge2$, with $\ge$ & \texttt{sign\_align\_all} & \texttt{AlignAll}\\
Theorem~\ref{thm:end}, with $\ge$ & \texttt{endpoint\_general} & \texttt{EndAll}\\
Proposition~\ref{prop:energy} & \texttt{Res.cap}; \texttt{Res.second\_pos} & \texttt{Energy}\\
Lemma~\ref{lem:moments}, \eqref{eq:m3}; \eqref{eq:m4} & \texttt{weight\_quad}; \texttt{weight\_simple} & \texttt{Side}\\
Theorem~\ref{thm:scalar}; \eqref{eq:oneside} & \texttt{Poly.scalar\_pos}; \texttt{Poly.side\_small} & \texttt{Scalar}; \texttt{SmallAll}\\
Proposition~\ref{prop:second} & \texttt{second\_var} & \texttt{EndSmooth}\\
\eqref{eq:main} for $p=2$, proof of Section~\ref{sec:two} & \texttt{reverse\_collision} & \texttt{Collision}\\
\bottomrule
\end{tabular}
\medskip
\caption{Statements and their formal counterparts.}\label{tab:formal}
\end{table}

All declarations depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; in particular the computations in Section~\ref{ss:computer} do not use compiled evaluation. All modules were replayed with \texttt{leanchecker}, and \texttt{reverse\_renyi}, its entropy form, \texttt{endpoint\_general} and \texttt{sign\_align\_all} were checked, with all their dependencies, by the independent checker \texttt{nanoda}.

The formal proofs follow the text with two exceptions. In Section~\ref{sec:reduction} the conditional quantiles are replaced by conditional distribution functions, and general densities are reached by smoothing. In Section~\ref{sec:blocks} only positive smoothing times are considered, which suffices for the inequalities without strictness. \emph{Not} formalised are the cases of equality in Theorem~\ref{thm:main}, the strict inequalities in Theorems~\ref{thm:threshold}--\ref{thm:end}, the reversed inequality for $1<p<2$ with arbitrary $n$, the corollaries, the results of Section~\ref{sec:limits}, and the standard fact that the density of a sum of independent variables is the convolution of their densities.

\section{Questions}

\noindent(1) \emph{Stability.} For two identically distributed variables at order $1$ and at integer orders $p\ge2$, the deficit controls the $L^1$ distance to the exponential laws linearly \cite{KyDang,Aquila}. Does the deficit in \eqref{eq:main} control the $L^1$ distance of the $f_i$ to the extremal densities linearly, with a constant depending only on $p$, $n$ and the ratios of the $w_i$?

\smallskip\noindent(2) \emph{Log-concavity in the split.} Numerically, $r\mapsto\norm{h*g_{r,w}}_p$ is log-concave for every log-concave $h$ and every $p\in[1,\infty]$. For $p=\infty$ this is proved in \cite{Donie}. Proposition~\ref{prop:concave} shows that concavity of $\norm{h*g_{r,w}}_p^p$ would be too much to ask.

\smallskip\noindent(3) \emph{Orders below two.} Is $e^{h_p(X+Y)}\le e^{h_p(X)}+e^{h_p(Y)}$ for independent log-concave $X,Y$ and $1\le p\le2$? Equality holds for exponential variables of opposite orientation, and for $p=2$ the inequality is Theorem~\ref{thm:main} with $n=2$. We found no counterexample numerically. For $p=1$ compare the conjectures of Ball, Nayar and Tkocz \cite{BNT} and the results of \cite{FuLi2}.

\smallskip\noindent(4) \emph{The scalar inequality.} Is there a proof of Theorem~\ref{thm:scalar} that explains it?

\subsection*{Code and acknowledgments}
Generative AI tools (ChatGPT and Claude) assisted with proof exploration, Lean~4 formalisation, numerical checks and manuscript drafting; every theorem and dependency in the formalisation is machine-verified from the standard Lean~4 axioms and all mathematical arguments have been reviewed by the author, who takes full responsibility for the paper. The formal proof, the generators of the kernel computations and the numerical experiments are included as ancillary files with this paper and are available at:

\smallskip
\noindent\url{https://github.com/jpdonie/logconcave-renyi}


\begin{thebibliography}{18}
\raggedright

\bibitem{Aquila}
W.~Aquila, \emph{Sharp entropy bounds at integer R\'enyi orders for positive sums of two i.i.d.\ log-concave variables}, preprint, hexagon:2701.02226v1, 2027.

\bibitem{Ball}
K.~Ball, \emph{Logarithmically concave functions and sections of convex sets in $\R^n$}, Studia Math.\ \textbf{88} (1988), 69--84.

\bibitem{BNT}
K.~Ball, P.~Nayar and T.~Tkocz, \emph{A reverse entropy power inequality for log-concave random vectors}, Studia Math.\ \textbf{235} (2016), 17--30; arXiv:1509.05926.

\bibitem{Donie}
J.~P.~Donie, \emph{A sharp reverse min-entropy inequality for sums of independent log-concave random variables}, preprint, hexagon:2701.04512v1, 2027.

\bibitem{FMW}
M.~Fradelizi, M.~Madiman and L.~Wang, \emph{Optimal concentration of information content for log-concave densities}, High Dimensional Probability VII, Progr.\ Probab.\ 71, Birkh\"auser, 2016, pp.~45--60; arXiv:1508.04093.

\bibitem{FuLi}
Z.~Fu and J.~Li, \emph{A reverse entropy power inequality for i.i.d.\ log-concave random variables}, preprint, arXiv:2510.09206v4, 2026.

\bibitem{FuLi2}
Z.~Fu and J.~Li, \emph{R\'enyi entropy increments of weighted log-concave sums and differences}, preprint, arXiv:2612.29233, 2026.

\bibitem{HZZZ}
B.-X.~Han, G.~Zhan, C.~Zhou and Z.-N.~Zhu, \emph{Sharp Rogers--Shephard inequalities for R\'enyi entropy}, preprint, arXiv:2610.15716, 2026.

\bibitem{YK}
Y.~Kojima, \emph{reverse-rogozin}, Lean~4 source code, \url{https://github.com/YK-math/reverse-rogozin}, December 2026.

\bibitem{KyDang}
V.~K.~Ky and A.~Dang, \emph{Sharp reverse entropy power inequalities and linear stability on the line}, preprint, arXiv:2612.48466, 2026.

\bibitem{LooseEnds}
\emph{loose-ends}, no.~134, Lean~4 source code, \url{https://github.com/73is37backwards/loose-ends}, December 2026.

\bibitem{Mathlib}
The mathlib Community, \emph{The Lean mathematical library}, Certified Programs and Proofs (CPP 2020), ACM, 2020, pp.~367--381.

\bibitem{MNR}
J.~Melbourne, P.~Nayar and C.~Roberto, \emph{Minimum entropy of a log-concave variable with fixed variance}, Probab.\ Theory Related Fields \textbf{194} (2026), 2173--2191.

\bibitem{Lean4}
L.~de Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, Automated Deduction -- CADE 28, Lecture Notes in Comput.\ Sci.\ 12699, Springer, 2021, pp.~625--635.

\bibitem{Pandis}
C.~Pandis, \emph{Generalized entropic Rogers--Shephard inequalities}, preprint, arXiv:2612.43022, 2026.

\bibitem{Prekopa}
A.~Pr\'ekopa, \emph{On logarithmic concave measures and functions}, Acta Sci.\ Math.\ (Szeged) \textbf{34} (1973), 335--343.

\end{thebibliography}
\end{document}